\documentclass[11pt,a4paper]{article}
\usepackage[left=30mm,right=30mm,top=25mm,bottom=26mm,headheight=14pt,headsep=13pt,footskip=22pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[sc]{mathpazo}
\usepackage{microtype}
\usepackage{xcolor,fancyhdr}
\usepackage{tikz}
\usetikzlibrary{arrows}
\definecolor{link}{HTML}{155459}
\usepackage[colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link]{hyperref}
\hypersetup{pdftitle={Short jumbled-index queries and an exact saturation threshold},pdfauthor={Xiaobing Ma, Kezhuo Yang, and Daoyan Chen}}
\title{Short jumbled-index queries and an exact saturation threshold}
\author{Xiaobing Ma \and Kezhuo Yang \and Daoyan Chen}
\date{}
\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{0pt}
 {-3.1ex plus -.7ex minus -.4ex}{1.25ex plus .3ex}{\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}
 {-2.6ex plus -.6ex minus -.3ex}{.85ex plus .3ex}{\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}
 {-1.9ex plus -.4ex minus -.2ex}{-.64em}{\normalsize\bfseries}}
\makeatother
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}

\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\norm}[1]{\lVert #1\rVert_\infty}
\newcommand{\A}{A_2(n,[m],1)}
\definecolor{ink}{HTML}{243745}
\definecolor{teal}{HTML}{00695F}

\begin{document}
\thispagestyle{plain}
\begingroup\centering
{\fontsize{19}{22}\selectfont\bfseries Short jumbled-index queries and\\[2pt]
an exact saturation threshold\par}
\vspace{12pt}
{\large Xiaobing Ma\textsuperscript{1}\qquad Kezhuo Yang\textsuperscript{2}\qquad Daoyan Chen\textsuperscript{3}\par}
\vspace{7pt}
{\footnotesize
\textsuperscript{1}South China University of Technology\qquad
\textsuperscript{2}Shanghai Jiao Tong University\\[2pt]
\textsuperscript{3}Harbin Institute of Technology, Shenzhen\par}
\endgroup
\vspace{10pt}
\begingroup\small

\noindent\textsc{Abstract.}\enspace A query specifies the letter counts of a contiguous factor and asks for one matching position, or a report of absence. How many words can share the same answers to every query of length at most $m$? For binary words of length $n$, let $A$ be the largest such family size. We determine $n-\log_2 A$ up to constant factors throughout $1\le m\le n$. Its order changes at $n=m^{7/4}$ and is $n^{3/5}$ when $m=n$. For $m\ge8$ we determine the first length from which $A=2^{n-2m}$ holds permanently. This threshold is a shifted median of the waiting time for $m$ consecutive zeros and equals $2^{m+1}\ln 2+(3-\ln 2)m+O(1)$. The order bounds extend to fixed alphabets, several reported positions and positive-density sets of lengths.\par
\endgroup

\section{How much can a common answer hide?}
Ask where a binary word contains three consecutive letters with exactly two ones. The answer may be any matching position. If no such factor occurs, the answer must say so. For example, all four words
\[
 0011100,\qquad 0011101,\qquad 0011110,\qquad 0011111
\]
admit the same answers to \emph{every} query of length at most three. The prefix $00111$ supplies all required compositions except three zeros, which are absent in every word. How large can a family with this property be?

\paragraph{Model.}
Fix an alphabet $\{0,\ldots,d\}$ of size $q=d+1\ge2$. Let $X(i)$ be the vector of letter counts in the first $i$ letters. For integers $1\le m,s\le n$, choose a nonempty set of widths $W\subseteq[m]=\{1,\ldots,m\}$. A query consists of $k\in W$ and a nonnegative integer vector $a$ with coordinate sum $k$. Its matching starts are
\[
 S(k,a)=\{i:0\le i\le n-k,\ X(i+k)-X(i)=a\}.
\]
The answer must be a subset of $S(k,a)$ of size $\min\{s,|S(k,a)|\}$. A table assigns one answer to each query. A family is compatible if one table is valid for every member. In particular, when an answer contains fewer than $s$ starts, it lists \emph{all} occurrences in every member. Write
\[
 A_q(n,W,s)=\max_{\mathcal C\ \mathrm{compatible}}|\mathcal C|,
 \qquad D=n-\log_q A_q(n,W,s).
\]
Thus $q^{-D}$ is the largest fraction of all words that a single table can retain.

\paragraph{Related work.}
Afshar, Amir, Goodrich and Matias~\cite[Theorem~11]{AJI} exhibited two words that an adversary can keep indistinguishable under jumbled-index queries. Their model gives the case $W=[n]$, $s=1$. We maximize the number of words sharing an entire answer table. Returning the leftmost occurrence, as in the indexing problem of Kociumaka, Radoszewski and Rytter~\cite{KRR}, removes the adversary's choice.

For binary words, a table recording only existence can be stored by the minimum and maximum weight at each width~\cite{CM}. The corresponding extremal questions for full width sets appear in Lipt\'ak's problem list~\cite[Problems~2 and~6]{Lip}. In that setting a largest class has deficit of order $\sqrt n$~\cite{MYC}. Requiring a common start changes the order to $n^{3/5}$ by Theorem~\ref{th:order}.

\newpage
\paragraph{Two changes of scale.}
In the binary case with one reported start, the deficit grows as a power of $n$ up to $n=m^{7/4}$ and then as a fourth root of a logarithmic term, until its order reaches $m$. The point where $D$ becomes \emph{exactly} $2m$ requires a separate extremal argument.

\begin{theorem}[Order of the deficit]\label{th:order}
Fix $q\ge2$ and $0<\eta\le1$. Suppose $|W|\ge\eta m$. Put
\[
 G(x)=\max\{s x^d,\sqrt{ms x^d}\},\qquad n_0=mG(\sqrt m).
\]
Then $D\asymp_{q,\eta}G(x)$ uniformly in $n,m,W,s$, where
\[
 \begin{cases}
 x^2G(x)=n,\quad 1\le x\le\sqrt m,& n\le n_0,\\
 x=\min\{m,\sqrt{m(1+\ln(n/n_0))}\},& n\ge n_0.
 \end{cases}
\]
In particular, for $q=2$ and $s=1$,
\begin{equation}\label{eq:binary}
 D\asymp_\eta
 \begin{cases}
 n^{1/5}m^{2/5},& n\le m^{7/4},\\[2pt]
 \min\{m,\,m^{3/4}(1+\ln(n/m^{7/4}))^{1/4}\},& n\ge m^{7/4}.
 \end{cases}
\end{equation}
\end{theorem}

The implicit constants depend only on the subscripts. The first equation has a unique solution since $G(1)\le n$ and $x^2G(x)$ is strictly increasing. Both definitions give $x=\sqrt m$ at $n_0$. In the binary specialization $G(x)=\sqrt{mx}$ throughout the indicated range.

\begin{theorem}[Exact maximum and saturation]\label{th:exact}
Let $m\ge8$ and let $F_m(t)$ count binary words of length $t$ avoiding $0^m$.
\begin{enumerate}
\item[(i)] If $3n\ge4\cdot 2^m$, then
\begin{equation}\label{eq:max}
 \A=\max\{2^{n-2m},\,F_m(n-2m+1)\}.
\end{equation}
\item[(ii)] For every $n\ge2m$, the equality $\A=2^{n-2m}$ holds if and only if $n\ge N_m$, where
\begin{align}
 N_m&=2m-1+\min\{t\ge0:2F_m(t)\le2^t\}\label{eq:median}\\
    &=2^{m+1}\ln 2+(3-\ln 2)m+O(1).\notag
\end{align}
For $2m\le n<N_m$ the maximum is strictly larger than $2^{n-2m}$.
\end{enumerate}
\end{theorem}

The two ranges matter. At $n=2m$, put $r=\ceil{m/2}$ and fix the prefix $0^r1^m$. A window of width $k\le m$ cannot meet both the initial zeros and the free suffix. Its zero count is at most $\min(k,r)$, and every count $z$ up to that bound occurs at the common start $r-z$. The free suffix gives $2^{\floor{m/2}}$ words, whereas the right side of \eqref{eq:max} is only two.

\paragraph{Covering words.}
A covering word supplies at least one occurrence of every composition of a prescribed width~\cite{BLS}. Ireland~\cite[Theorem~2]{Ireland} determines which sets of widths can be fully covered for $q\ge3$. We need a short word giving several occurrences of all compositions with bounded count differences, simultaneously at every width up to a cutoff. We also bound count differences along every prefix and require a return to zero. Other compositions may occur as well. The cost of this construction matters even when the cutoff greatly exceeds the bound on count differences.

\paragraph{Plan.}
Sections~\ref{sec:two} and~\ref{sec:median} prove Theorem~\ref{th:exact} independently. For Theorem~\ref{th:order}, Section~\ref{sec:lower} counts the constraints imposed by a table. Sections~\ref{sec:cover} and~\ref{sec:family} construct a table attaining the resulting order of magnitude.

\section{Two competing families}\label{sec:two}
We prove Theorem~\ref{th:exact}(i). Take $q=2$, $s=1$, $W=[m]$ and $m\ge8$. For every $n\ge2m$ we have
\begin{equation}\label{eq:lb}
 A_2(n,[m],1)\ \ge\ \max\{2^{n-2m},F_m(n-2m+1)\}.
\end{equation}
Indeed, fix the prefix $0^m1^m$ and leave the remaining bits free. Every requested composition occurs across or next to the junction. Alternatively, fix $0^{m-1}1^m$ and append a word avoiding $0^m$. The only missing composition is $m$ zeros, and the final one of the prefix prevents a new all-zero run across the join.

The first family fixes one more bit than the second. In exchange, its suffix is unrestricted. Their size ratio, with the second in the numerator, is $2p_m(n-2m+1)$, where $p_m(t)=2^{-t}F_m(t)$. Figure~\ref{fig:cross} illustrates the competition. It remains to rule out a larger family.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.207cm,y=.305cm,font=\footnotesize,>=latex]
 \foreach \v/\lab in {-4/0.96,-2/0.98,0/1.00,2/1.02,4/1.04}{
   \draw[ink!17] (-25,\v)--(25,\v);
   \node[left] at (-25,\v) {$\lab$};}
 \draw[ink] (-25,5.65)--(-25,-5.55)--(25,-5.55);
 \foreach \u/\lab in {-20/350,-10/360,0/370,10/380,20/390}{
   \draw[ink] (\u,-5.55)--++(0,-.22) node[below] {$\lab$};}
 \node[right] at (25,-5.55) {$n$};
 \draw[ink,densely dashed,line width=.65pt] (-25,0)--(25,0);
 \draw[teal,densely dashed,line width=.75pt] plot coordinates {(0,0.003969) (1,-0.194480) (2,-0.392535) (3,-0.590197) (4,-0.787467) (5,-0.984346) (6,-1.180833) (7,-1.376931) (8,-1.572640) (9,-1.767960) (10,-1.962893) (11,-2.157438) (12,-2.351598) (13,-2.545373) (14,-2.738763) (15,-2.931769) (16,-3.124392) (17,-3.316633) (18,-3.508492) (19,-3.699971) (20,-3.891070) (21,-4.081789) (22,-4.272130) (23,-4.462094) (24,-4.651680) (25,-4.840890)};
 \draw[teal,line width=1.45pt] plot coordinates {(-25,5.095495) (-24,4.886942) (-23,4.678804) (-22,4.471078) (-21,4.263765) (-20,4.056862) (-19,3.850371) (-18,3.644289) (-17,3.438616) (-16,3.233352) (-15,3.028495) (-14,2.824044) (-13,2.619999) (-12,2.416359) (-11,2.213122) (-10,2.010290) (-9,1.807859) (-8,1.605831) (-7,1.404203) (-6,1.202976) (-5,1.002148) (-4,0.801718) (-3,0.601686) (-2,0.402051) (-1,0.202812) (0,0.003969)};
 \draw[teal,line width=1.45pt] (0,.003969)--(1,0)--(25,0);
 \draw[ink!65,densely dotted] (1,-5.55)--(1,0);
 \fill[teal] (1,0) circle (1.65pt);
 \draw[<-] (1,.28)--(4,2.35) node[right] {$N_8=371$};
 \node[teal,anchor=west] at (-16,4.7) {$2p_8(n-15)$};
 \node[anchor=south] at (18,.22) {free suffix};
 \node[anchor=west,fill=white,inner sep=1pt] at (-23,-2.2) {$n=370\quad 1.000040$};
 \node[anchor=west,fill=white,inner sep=1pt] at (-23,-3.65) {$n=371\quad 0.998055$};
\end{tikzpicture}
\caption{Family sizes divided by $2^{n-16}$ for $m=8$. The solid line joins the maxima at integer lengths. Dashes mark the smaller candidate. The two annotated ratios are for the suffix avoiding $0^8$, rounded to six decimal places.}
\label{fig:cross}
\end{figure}
\subsection{Counting from two forced runs}
For the upper bound assume $3n\ge4\cdot 2^m$. Fix a nonempty family $\mathcal C$ sharing a table. If either letter is absent in any member, the width-one answers force the entire family to be a singleton. Otherwise, for $i=0,1$ let $r_i$ be the longest run of $i$, capped at $m$. The pure queries determine both $r_i$ and give common positions of two disjoint runs. Exchanging letters and reversing all words if needed, assume $r_0\le r_1$ and that the displayed zero run is on the left. Put $d_i=m-r_i$. If $d_i>0$, every member avoids $i^{r_i+1}$.

Remove the two displayed runs. We may also remove one adjacent bit if its value is forced. Write $h=0$ or $1$ for the number of extra bits removed. The three remaining intervals, possibly empty, have lengths $\ell_1,\ell_2,\ell_3$ with sum
\[
 L=n-2m+d_0+d_1-h.
\]
Their contents determine the word. Thus $|\mathcal C|/2^L$ is at most the probability that independent fair bits on these intervals satisfy all the internal run restrictions. We impose no restrictions across interval boundaries.

\paragraph{Counting forbidden runs.}
Write $p_a(t)=2^{-t}F_a(t)$. For $t>a$, the first run of $a$ zeros ending at $t$ must be preceded by a one. Hence
\[
 p_a(t)=p_a(t-1)-2^{-a-1}p_a(t-a-1)
 \le (1-2^{-a-1})p_a(t-1),
\]
by monotonicity. For $d_i>0$ put $a=r_i+1\le m$ and $U=\sum_{j=1}^3(\ell_j-a)_+$. Then
\[
 U\ge n-5m-1\ge \tfrac98\,2^m,
 \qquad
 \prod_{j=1}^3 p_a(\ell_j)\le \exp(-U/2^{r_i+2})
 \le \exp(-9\cdot 2^{d_i}/32).
\]
Here $(5m+1)/2^m$ decreases from $41/256$ at $m=8$. Complementing the bits gives the same estimate for ones.

Avoiding a zero run is increasing in the bits, while avoiding a one run is decreasing. Their joint probability is at most the product by Harris's inequality. For completeness, condition on the last bit and apply induction to the remaining bits. The two conditional probabilities move in opposite directions, so the mean of their products is at most the product of their means. Consequently, with $f(0)=1$ and $f(j)=2^j\exp(-9\cdot2^j/32)$ for $j>0$,
\begin{equation}\label{eq:run}
 |\mathcal C|/2^{n-2m}\le 2^{-h} f(d_0)f(d_1).
\end{equation}

\subsection{Excluding the other run profiles}
We have $f(1),f(2)<\sqrt2$ and $f(3)=8e^{-9/4}<1$. Since $f(j+1)/f(j)=2\exp(-9\cdot 2^j/32)$ for $j\ge1$, all later values are below one as well. If $d_0=0$ then $d_1=0$ and the forced runs give the desired bound directly.

\paragraph{A forced neighbor.}
Suppose $d_0>0$. If there is a position immediately adjacent to the displayed zero run and outside both displayed runs, its bit must be a one by maximality. Otherwise the zero run begins the word and touches the displayed one run. If $d_1>0$, the bit after that run exists since $n>2m$ and must be zero. In either case we can take $h=1$ in \eqref{eq:run}, giving $|\mathcal C|<2^{n-2m}$.

\paragraph{An initial pair of runs.}
It remains to consider a fixed prefix $0^{m-d_0}1^m$ with $d_1=0$. For $d_0\ge3$ use \eqref{eq:run} with $h=0$ and $d_1=0$. For $d_0=1$ the suffix must avoid $0^m$, giving at most $F_m(n-2m+1)$ choices.

Suppose now that $d_0=2$. The free suffix has length $t=n-2m+2$, and $0^{m-1}$ is forbidden everywhere. Consider the query for a length-$m$ window of weight one.

\paragraph{The query returns a position.}
Such a window must lie entirely in the suffix. A start in the zero run or before the last one of the displayed one run gives at least two ones. A start at the last one would require $m-1$ consecutive zeros. Hence the common answer restricts the suffix to at most $m2^{t-m}\le2^{t-2}$ possibilities.

\paragraph{The query reports absence.}
Every length-$m$ window contains at least two ones. In each block of $m+1$ bits, consider the $m$ ways to fill the middle $m-1$ bits with weight zero or one. For each, the endpoint pairs $00,01,10$ are forbidden because one of the two length-$m$ windows then has weight at most one. Using $T=\lfloor t/(m+1)\rfloor$ disjoint blocks, the fraction of admissible suffixes is at most
\[
 (1-3m/2^{m+1})^T\le \exp(-3mT/2^{m+1})<1/4,
\]
since $T\ge (n-3m+1)/(m+1)$ and
\[
 \frac{3mT}{2^{m+1}}\ge
 \frac{m}{m+1}\left(2-\frac{9m-3}{2^{m+1}}\right)
 \ge\frac89\left(2-\frac{72}{512}\right)>\ln4.
\]
Both answers thus give at most $2^{t-2}=2^{n-2m}$ words. This proves equality in \eqref{eq:lb} throughout the stated range.\hfill$\square$

\section{The first permanent equality}\label{sec:median}
Let $p_t=F_m(t)/2^t$ be the classical run-avoidance probability~\cite{Schilling}. Write $a=2^{-m-1}$ and $\delta_t=1-p_t/p_{t-1}$ for $t\ge1$. We have $p_0=\cdots=p_{m-1}=1$ and $p_m=1-2a$. For $t>m$ a first occurrence of $0^m$ ending at $t$ must be preceded by a 1, giving
\[
 p_t=p_{t-1}-a p_{t-m-1},\qquad
 \delta_t=a\prod_{j=t-m}^{t-1}(1-\delta_j)^{-1}.
\]
For $t>m$, induction using $(1-2a)^m\ge1-2ma\ge1/2$ gives $0\le\delta_t\le2a$ and then $a\le\delta_t\le a/(1-2ma)$. At $t_0=\lceil(4/3)2^m\rceil$, summing $-\ln(1-z)\le z/(1-z)$ and using $\delta_m=2a$ gives
\[
 -\ln p_{t_0}\le\frac{(t_0-m+2)a}{(1-2ma)(1-2a)}
 \le \frac23\cdot\frac{32}{31}\cdot\frac{256}{255}<\ln2.
\]
Here $m\ge8$. At $t=2^{m+1}$ we have $-\ln p_t\ge(t-m)a>\ln2$. Since $p_t$ decreases strictly from $t=m$ onward, the first crossing occurs beyond $t_0$. Put
\[
 N_m=2m-1+\min\{t:p_t\le1/2\}.
\]
For $2m\le n<N_m$ the second term in \eqref{eq:lb} strictly exceeds the first. For $n\ge N_m$ we are in the range of equality in \eqref{eq:lb} and the first term attains the maximum. Equivalently, $N_m-(2m-1)$ is the lower median of the waiting time for the first run of $m$ zeros. This proves the equivalence in Theorem~\ref{th:exact}(ii).

\paragraph{The correction to the leading term.}

Substitution in the product for $t>2m$ gives $a(1+ma)\le\delta_t\le a(1-2ma)/(1-3ma)$. Expanding $-\ln(1-\delta_j)$ and summing, for $2m<t=O(1/a)$ we obtain
\[
 \ln p_t=-ta+(m-2)a-(m+1/2)ta^2+O(m^2a^2).
\]
Here $\delta_m=2a$ and the next $m$ terms are $a+O(ma^2)$. For all later terms $\delta_j=a+ma^2+O(m^2a^3)$. The expansion remains valid for linear interpolation of the log probabilities. Solving at $-\ln2$ gives $N_m$ as the ceiling of
\[
 2^{m+1}\ln2+(3-\ln2)m-3-\tfrac12\ln2+O(m^2 2^{-m}).
\]
This proves the asymptotic assertion. The error matters when rounding. Dropping it at $m=8$ gives 370 instead of 371.

\paragraph{Integer examples.}
The exact criterion gives
\[
 N_8=371,\qquad N_9=728,\qquad N_{24}=23\,258\,212,\qquad
 N_{32}=5\,954\,089\,015.
\]
For the last two values we used the $m$ transient states $0,\ldots,m-1$ of the trailing zero count. Start at zero. A one resets the count and a zero increments it, discarding a path when the count reaches $m$. The surviving mass after $t$ fair steps is $p_t$. We evaluated the two adjacent times at each proposed crossing by binary powering of the transition matrix. Rounding each entry of each nonnegative matrix product down and up to multiples of $2^{-160}$ gives enclosing intervals. The lower endpoint before the crossing exceeds $1/2$ and the upper endpoint at the crossing is below $1/2$.

\subsection{An exact value for larger quotas}
The following formula applies even if only the largest width is queried. It gives a sufficient length for equality.

\begin{proposition}\label{prop:quota}
If $m\in W\subseteq[m]$, $E=m+s(m+1)-1$ and $\floor{n/m}\,2^{-m}\ge8E$, then
\[
 A_2(n,W,s)=2^{n-E}.
\]
\end{proposition}
\begin{proof}
Begin with $s+1$ alternating runs of length $m$. If $b_i$ runs have symbol $i$, extend one of them by $s-b_i$ positions, for each $i=0,1$. The resulting prefix has length $E$ and contains $s$ pure factors of each symbol at width $m$. Each of the $s$ interfaces supplies every mixed composition at every width up to $m$. The suffix is free.

If some answer at width $m$ is short of its quota, fix this query. Under fair bits let $Z$ count its matches among $\floor{n/m}$ disjoint windows. This binomial variable has mean $\mu\ge8E$. Since every compatible word has $Z<s$, the compatible fraction is at most
\[
 \Prb(Z<s)\le2^s\E[2^{-Z}]\le2^s e^{-\mu/2}
 \le 2^s e^{-4E}<2^{-E}.
\]
Otherwise the table reports $s(m+1)$ distinct starts at width $m$. Choose a reported pure window and omit its $m$ known bits. For each other reported window omit its first bit if it starts to the left of the chosen one, and its last bit if it starts to the right. All $E$ omitted positions are distinct. Keep every other bit, including those in gaps. Decode each side in order of increasing distance from the chosen start. In each window its weight and the other $m-1$ bits now determine the missing bit. Thus the encoding is injective.
\end{proof}

\section{How many constraints does a table impose?}\label{sec:lower}
We prove the lower bound on $D$ in Theorem~\ref{th:order}. Constants in this section may depend on $q$ and $\eta$.

\paragraph{Counting pairs of cuts.}
In a largest compatible family, cuts $i,j$ are equivalent if $X(j)-X(i)$ is constant over the family. Mark all cuts except the first of each class. A decoder for this family knows the classes and their fixed differences. At a marked cut $j$ with representative $i<j$, it already knows $X(i)$ and $X(j-1)$. Hence it recovers $X(j)$ and the letter $X(j)-X(j-1)$. Only letters at unmarked positive cuts must be transmitted. If $B$ cuts are marked, then $A_q(n,W,s)\le q^{n-B}$, so $B\le D$. Each reported position forces a distinct equivalent pair, since the pair determines the query. For one width the right endpoints are distinct as well. If $Z_k$ counts all returned starts at width $k$, summing over classes of sizes $1+b_i$ gives
\begin{equation}\label{eq:cuts}
 Z_k\le D,\qquad \sum_k Z_k\le\sum_i\binom{1+b_i}2\le D(D+1)/2.
\end{equation}

In particular $D\ge1$ since some answer is nonempty. For $m<4/\eta$ and $n<2m$ all parameters are bounded, so the claim follows. Otherwise put $c=\eta/8$. If $m\ge4/\eta$, discard widths below $cm$ or above $(1-c)m$. This removes at most $2cm+1\le\eta m/2$ widths. If $m<4/\eta$ and $n\ge2m$, any one width suffices. In both cases at least $cm$ queried widths satisfy $k\ge cm$ and $n-k\ge cn$.

At each such width $Z_k\ge\min(s,n-k+1)\ge cs$. The two bounds in \eqref{eq:cuts} thus give $D\gtrsim G(1)$, enough for bounded $x$. For larger $x$, let $r_k$ be the larger of one and the number of answers at width $k$ reporting $s$ starts. At each start the table allows at most $r_k$ compositions. If the start occurs in an answer of size less than $s$, its composition is fixed. Otherwise only compositions reported at full quota can occur there.

\paragraph{When $n\le n_0$.}
The maximum mass of a composition of $\ell$ independent uniform letters is at most $C_q\ell^{-d/2}$ by balancing the counts and applying Stirling's formula. Set $\ell=\lceil(2C_qr_k)^{2/d}\rceil$. If $\ell>k$, then $r_k\gtrsim k^{d/2}\gtrsim x^d$. Otherwise expose the first $k$ letters and slide by $\ell$ steps at a time. Conditional on the past, the outgoing letters are known and the new letters must hit a translated set of at most $r_k$ compositions. Each test succeeds with probability at most $1/2$. Since a random word belongs to the family with probability $q^{-D}$,
\[
 D\log_2 q\ge\lfloor(n-k)/\ell\rfloor.
\]
Since $\ell\asymp_q r_k^{2/d}$ and $n-k\ge cn$, if $D<G(x)$ this forces $r_k\gtrsim(n/(D+1))^{d/2}\gtrsim x^d$.

\paragraph{When $n\ge n_0$.}
Now $\sqrt m\le x\le m$. There are $\gtrsim_{q,\eta}x^d$ compositions with counts within $\alpha x$ of $k/q$ for sufficiently small fixed $\alpha>0$, by varying the first $d$ counts in a smaller box. Each has mass at least
$c_q m^{-d/2}\exp(-x^2/(2m))$. Indeed Stirling's formula gives the exponential factor $\exp(-k\sum p_i\ln(qp_i))$ at proportions $p_i$. Taylor expansion bounds the exponent in magnitude by $C_q\alpha^2x^2/k$ since the linear terms cancel.

If $r_k$ is below half this number, each of $\lfloor n/k\rfloor$ independent disjoint windows misses its allowed set with probability at least $c'\exp(-x^2/(2m))$. Consequently
\[
 D\gtrsim(n/m)e^{-x^2/(2m)}\gtrsim G(\sqrt m)\sqrt{n/n_0}\gtrsim_q G(x).
\]
Here $x^2/m\le1+\ln(n/n_0)$. The last step uses $(1+\ln u)^{d/2}=O_q(\sqrt u)$ for $u\ge1$. Otherwise in either regime $r_k\gtrsim x^d$ for all selected widths, so $Z_k\ge s r_k$ for large $x$. The two inequalities in \eqref{eq:cuts} yield $D\gtrsim G(x)$.\hfill$\square$

\section{A short word covering many compositions}\label{sec:cover}
We now turn to the construction for Theorem~\ref{th:order}. Its first ingredient is a single word with prescribed occurrences at many widths. Set $Y_j=X_{j-1}-X_j$ for $1\le j\le d$. For displacement $v$ over $k$ steps the composition $a$ is unique, since
\[
 \lambda(v):=\sum_j jv_j=k-qa_d,\qquad a_i=a_d+\sum_{j=i+1}^d v_j.
\]
Thus $\lambda(Y(t))\equiv t\bmod q$. Between any two states, choose counts with minimum zero realizing their difference and order the letters arbitrarily. This costs $O_q(\norm{v})$ steps. One copy of each letter is a loop. Repeating a $q$-step loop at a state gives a \emph{platform}. At loop boundaries the walk is exactly at the prescribed state.

\begin{lemma}[Simultaneous coverage]\label{lem:cover}
Given integers $K,H,s\ge1$, some fixed walk from zero back to zero has length $O_q(K+sH^d)$ and stays in $[-C_q H,C_q H]^d$. For each $k\le K$ every realizable displacement of norm at most $H$ occurs at $s$ or more distinct starts. Extra displacements are allowed.
\end{lemma}

\begin{proof}
We use short runs for the small widths. For larger widths we choose the two endpoint blocks by their labels, then adjust the positions within them.

Take $L=C'_q H$, with $C'_q$ a sufficiently large multiple of $4q$. For $k\le L$ concatenate
$0^L 1^{b_1}\cdots(d-1)^{b_{d-1}}d^L$
over $0\le b_j\le L$, completing each segment to $L$ copies of each letter. Trimming the two outer runs realizes every composition at these widths. Repeat $s$ times, at cost $O_q(sH^d)$.

\paragraph{Label differences.}
Put $e=d-1$, $B=16H$. For $e>0$ choose a prime $B^e<p<2B^e$ by Bertrand's postulate. For $e=0$ take $p=5$. Put $J=\lceil K/L\rceil+1$. Two lists of labels in $\{0,\ldots,p-1\}$ of total size $O(J+sp)$ suffice to ensure that for every $1\le j\le J$ and residue $b$, one list contains $s$ distinct source indices $i$ satisfying
\begin{equation}\label{eq:labels}
 c_{i+j}-c_i\equiv b\pmod p.
\end{equation}
First take $c_i=i^2\bmod p$, $0\le i<J+sp$. For $p\nmid j$, the difference $2ji+j^2$ covers every residue once per period. For $j=ap$ use a second list of $M$ periods, with $M$ the first power of two at least $\max(16s,8\lceil J/p\rceil)$. Put $c_{tp+u}=(u+\tau_t)^2\bmod p$ for $0\le u<p$, where $\tau_t$ is binary digit-sum parity. For at least $M/16$ indices $t<M/2$ one has $\tau_t=0,\tau_{t+a}=1$. The differences there are $2u+1\bmod p$.

To verify the parity claim, for odd $a=2b+1$ pair the sources $2v,2v+1$. Their symbols differ, while the two targets agree whenever $v+b$ is even. At least $M/8$ symbols change. The numbers of ones in source and target intervals differ by at most one by adjacent pairing. Thus at least $M/16$ changes are in the required direction by rounding for $M\ge16$. For $M=8$ the only admissible positive shift is one, and source zero works. For even $a=2^h a'$ apply the mismatch count at $M/2^h,a'$. Each mismatch expands into $2^h$ changes, half in each direction, by binary digit parity.

\paragraph{Integer carries.}
For $e>0$ let $z(c)$ consist of the low $e$ base-$B$ digits of $c$, least significant first. The remaining digit $u(c)$ is zero or one. For a desired $v$, take
\[
 b=\lfloor p/2\rfloor+\sum_{\nu=1}^e v_\nu B^{\nu-1}.
\]
Since $H(1+\cdots+B^{e-1})<B^e/15$, we have $p/3<b<2p/3$. Since the circular distance between the labels exceeds $p/3$, the two labels $c,c'$ in any solution of \eqref{eq:labels} belong to different classes under $\lfloor4c/p\rfloor$. The correction $\theta=(v_1,\ldots,v_e)-z(c')+z(c)$ belongs to a predetermined set of $O_q(1)$ vectors. Indeed $|\theta_\nu|\le B+H$ and
\[
 \sum_\nu\theta_\nu B^{\nu-1}
 =-\lfloor p/2\rfloor+\epsilon p+(u(c')-u(c))B^e,\qquad \epsilon\in\{0,1\}.
\]
For each of the six right sides, reduction modulo $B$ leaves a bounded number of choices for the lowest digit. Subtract it, divide by $B$ and continue. For $e=0$ take the empty vector and $b=2$, which still separates the classes.

\paragraph{From labels to positions.}
For each list, ordered pair of distinct classes and possible correction, build a separate walk. Concatenate one closed block of $L$ steps per label. For a source-class label $c$, reach $(z(c),0)$ from zero, stay on a platform and return. The platform covers $[L/16,15L/16]$ relative to the block start. For a target-class label $c'$ start closed excursions at $L/4$ and $3L/4$, each visiting
\[
 (z(c')+\theta,y),\quad -H\le y\le H
\]
in increasing order. Connecting the first and last states to zero costs $O_q(H)$, as does the sweep by unit increments. Thus each excursion fits in $L/16$. All closed lengths are multiples of $q$. Fill gaps and the remaining blocks with loops at zero. The uniform coordinate bound follows because all paths between successive prescribed states have length $O_q(H)$.

For $k=aL+r$ with $a\ge1$ and $0\le r<L$, take $j=a$ and the later excursion if $r\le L/2$. Otherwise take $j=a+1$ and the earlier excursion. For each solution of \eqref{eq:labels} use its classes and its correction. From the visit to $y=v_d$ at excursion time $w\le L/16$, going back $k$ steps lands at relative time $3L/4-r+w$ or $L+L/4-r+w$ in the source block. Both are on the platform. At the target time $t$ we have $t\equiv\lambda((z(c),0))+\lambda(v)\pmod q$. Since $\lambda(v)\equiv k\pmod q$, $t-k$ is a loop boundary on the source platform. Distinct sources give distinct starts across and within copies. The cost is $O_q((J+sp)L)=O_q(K+sH^d)$.
\end{proof}

\paragraph{Consequence.}
The minimum length for simultaneous coverage is $\Theta_q(K+s\min(H,K)^d)$. Use $\min(H,K)$ in the lemma. For the reverse inequality one width $K$ requires $\Omega_q(\min(H,K)^d)$ compositions, by varying the first $d$ counts of a balanced composition by integers from 0 to $\lfloor\min(H,K)/(4q^2)\rfloor$ and adjusting the last. If the allowed increment is positive, the last count stays nonnegative and adjacent counts differ by at most $1+\min(H,K)/(4q)\le H$. Each composition requires $s$ distinct starts, and a width-$K$ factor alone requires length $K$.

\section{Constructing a large compatible family}\label{sec:family}
We prove $D\lesssim_q G(x)$ for all widths in $[m]$. Deleting rows then suffices for every $W$. The key is to give each composition occurring in a window whose letters vary across the family at least $s$ fixed witnesses. All other compositions have their full set of starts fixed, so a common table exists even for answers below quota.
\paragraph{Walks inside a box.}
Let $Q=\{0,\ldots,H\}^d$. A letter adds a unit at the first cell, moves one unit from a cell to the next, or removes one at the last cell. Every nonnegative count vector with the right displacement between two states of $Q$ can be scheduled inside $Q$. A remaining move blocked by an empty source requires another remaining move supplying it, by nonnegativity of the final state. A full destination requires a move draining it. If all moves are blocked, the dependencies form a cycle on a line. Two adjacent moves would have to find their shared cell both empty and full. Thus a legal move exists and induction applies.

Minimal counts with one zero give connections of length at most $B_0=qdH$. Adding the same number to every count gives all longer lengths in the same residue class. In particular, at each state we can choose a $q$-step loop staying in the box, even at a corner. Unit grid edges cost at most $q$ steps. Traversing a spanning tree in both directions gives a fixed closed tour of $Q$ based at zero, of length $w=O_q(H^d)$.

For large $H$ and $q\mid b$, $b\ge2B_0$, the number of free loops of length $b$ at zero is at least
\begin{equation}\label{eq:box}
 q^{b-O_q(H+b/H^2+1)}.
\end{equation}
Spend at most $B_0$ steps reaching the center $(\floor{H/2},\ldots,\floor{H/2})$ and reserve $B_0$ to return. Fill the middle uniformly in blocks of $\ell=\lfloor\delta H^2\rfloor$ steps. From within sup distance $H/8$ of the center require net motion toward it in each coordinate of magnitude in $[\sqrt\ell/2,\sqrt\ell]$. This preserves that box for $\delta<1/64$. There are $\Omega_q(\ell^{d/2})$ such vectors with $\lambda(v)\equiv\ell\bmod q$ by adjusting the first coordinate. Each composition is within $O_q(\sqrt\ell)$ of the mean, so the Stirling estimate of Section~\ref{sec:lower} gives a total probability at least $p_q>0$. This lower bound can be fixed independently of $\delta$ once $\ell$ is large. In each coordinate the chance of ever moving by $H/4$ is at most $16\ell/H^2$ by the second moment at first crossing, using independent mean-zero increments of variance at most one. Choose $16d\delta<\min(p_q/2,1/2)$. Only confinement is required in the last partial block. The reserved connection has the correct residue by $\lambda(Y(t))\equiv t\bmod q$ and $q\mid b$ and the middle remains readable, proving \eqref{eq:box}.

\paragraph{Fixed platforms.}
For $n\le n_0$ take $H=\lceil x\rceil$. Bounded $H$ costs $O_q(G(x))$ using a singleton, since $n=x^2G(x)$. Otherwise choose $P$ the first multiple of $q$ above a large constant times $G(H)$. Set
\[
 F=q\lfloor P/(2qs)\rfloor\asymp P/s,\qquad F\ge w+2B_0 .
\]
This is possible because $G(H)\ge sH^d$ and $w+2B_0=O_q(H^d)$. For a fixed integer $a>2C_q+2$, where $C_q$ is the covering lemma's constant, visit every point $z\in H\{-a,\ldots,a\}^d$ from zero, spending $P$ steps on a platform at each point and returning to zero each time. Stay inside $[-aH,aH]^d$ by the translated box argument above. Let $K=O_q(P)$ be the length of this sequence. \emph{Prepend} the covering lemma's fixed word for $K,2H,s$. The entire prefix has length $R=O_q(P)$ and lies inside the larger box. Its final $K$ steps contain all platforms.

From $R$ place $J=\min(\lceil(m+P)/F\rceil,\lfloor(n-R)/F\rfloor)$ blocks of $F$ steps, each a tour of $Q$ followed by an independently chosen free loop of length $F-w$. Fix all choices in blocks starting before $R+K$. Put $U=R+JF$. In the first regime fill the remaining word by one long free loop, reserving fewer than $q$ final steps along a fixed loop. If too short for \eqref{eq:box}, fill the remainder by fixed loops and a partial loop.

Assume $n$ exceeds a sufficiently large constant times $P$, so that $R+K<n$ and there is room for every required fixed block. Otherwise use a singleton. When $JF<m+P$, additionally keep a largest subfamily agreeing on the first and last $n-JF+P=O_q(P)$ letters. All words have fixed total composition since the final state is fixed. Thus every window with $k>JF-P$ then has fixed composition by subtracting its two exterior portions.

\paragraph{Checking the boundary.}
First, $JF\ge\min(K,m)$. This is clear if $JF\ge m+P$. Otherwise $JF>n-R-F\ge K$, since $R+K+F=O_q(P)$ and we have excluded small $n/P$. Hence a queried window of width $k\le\min(K,m)$ crossing cut $R$ is fixed. Within the part after $R$ its displacement has norm at most $H$, hence the covering word gives $s$ starts. For $K<k\le\min(m,JF-P)$, any window ending after $R$ has displacement in $[-aH,(a+1)H]^d$. Write this displacement as $y-z$ with $y\in Q$ and $z$ a grid point used above, by covering the interval in each coordinate. Translating the platform at $z$ by $k$ puts it inside $[R,U]$. Every such interval contains $s$ complete tours since $sF+w\le P$. From a visit to $y$ on each tour go back $k$ steps (Figure~\ref{fig:shift}). Congruence again gives state $z$. Thus any composition occurring at a variable position has at least $s$ common starts. All other compositions have their entire occurrence set fixed. This handles underfilled and empty answers.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=latex,font=\footnotesize]
 \draw[ink!60,->] (.15,0)--(12.6,0);
 \draw[ink!60,->] (.15,-1.7)--(12.6,-1.7);
 \draw[ink!55,densely dotted] (6,.8)--(6,-2.22) (12.3,.8)--(12.3,-2.22);
 \node[above] at (6,.8) {$R$};
 \node[above] at (12.3,.8) {$U$};
 \draw[fill=teal!9,teal] (1,-.14) rectangle (5.2,.14);
 \node[above] at (3.1,.23) {platform at $z$ of length $P$};
 \foreach \i in {0,...,6}{\draw[ink] ({6+1.05*\i},-.09)--++(0,.18);}
 \foreach \i in {0,...,5}{\draw[ink,fill=ink!16] ({6+1.05*\i},-.14) rectangle ++(.39,.28);}
 \draw[<->,ink] (8.1,.5)--(9.15,.5) node[midway,above] {$F$};
 \draw[ink,thin] (8.1,.24)--(8.1,.6) (9.15,.24)--(9.15,.6);
 \draw[teal,dashed] (6.9,-1.47) rectangle (11.1,-1.93);
 \foreach \a/\b in {1.35/7.25,3.45/9.35}{
    \draw[teal!60,thin,densely dotted] (\b,-.15)--(\b,-1.7);
    \draw[teal,line width=.85pt,->,shorten >=4pt] (\b,-1.7)--(\a,0);
    \fill[teal] (\a,0) circle(1.9pt) (\b,0) circle(1.9pt) (\b,-1.7) circle(1.9pt);
    \node[above,teal] at (\b,.16) {$y$};}
 \node[teal,fill=white,inner sep=1pt] at (3.9,-.735) {$-k$};
 \node[teal,fill=white,inner sep=1pt] at (6.76,-.955) {$-k$};
 \node[below] at (9,-1.97) {translated interval};
 \node[below] at (3.1,-1.97) {two common starts};
\end{tikzpicture}
\caption{Common starts for $s=2$ and $k>K$ (schematic). Each shaded part of a block is a fixed tour. The translated platform contains at least two full tours. Select a visit to $y$ on each and move back $k$ steps. The congruence for $\lambda$ puts both starts at loop boundaries with state $z$.}
\label{fig:shift}
\end{figure}
Since cuts between choices are fixed, the total deficit is at most
\[
 O_q(P+JH^d+n/H^2)
 =O_q(P+msH^d/P+sH^d+n/H^2)=O_q(G(x)).
\]

\paragraph{When $n\ge n_0$.}
Take $H=\lceil Cx\rceil$ for large $C=C(q)$. If $H\ge m$, cover all compositions directly by the lemma at cost $O_q(m+sm^d)=O_q(G(x))$, leaving a free suffix. Use a singleton if this does not fit. Otherwise suppose $n\ge4m$ and $n$ exceeds a sufficiently large constant times $P$. For smaller $n$ a singleton suffices, since $n<4m$ implies $G(\sqrt m)<4$ and hence bounded $n$. Now $R+m+P+F\le n$. The preceding layout therefore reaches $U$ with $m+P\le JF<m+P+F$, at cost $O_q(P+JH^d+JF/H^2)=O_q(P)$ since $H\ge\sqrt m$.

Beyond $U$, use independent blocks of length $m$ and a remainder. Require all partial displacements relative to each block start to have norm at most $H/8$. Windows there cross at most two blocks and have norm at most $3H/8$. A window crossing $U$ starts after $R$ because $JF\ge m+P$. Its displacement has norm at most $9H/8$ since $Y(U)=0$. Both are covered by the slack $2H$ and by the grid argument. The exponential maximal bound for centered increments in $[-1,1]$ gives failure probability at most $2d\exp(-H^2/(128m))$ per block, by stopping the exponential supermartingale at first crossing. For $C$ large this costs $O_q((n/m)\exp(-H^2/(128m)))=O_q(G(x))$, as $H<m$ means the cap is inactive. This proves Theorem~\ref{th:order}.\hfill$\square$

\section{Verification and scope}
In Lean 4.12.0 with Std we verified the binary, single-start case of Theorem~\ref{th:order} in integer form. For $m\le C|W|$ with $C$ a positive integer, the proof bounds $A=A_2(n,W,1)$ using positive integers $t,b$ satisfying
\[
 A2^b\le2^n\le A2^{34\,640\,000\,000t},\qquad t\le512Cb.
\]
If $n^4\le m^7$, then $t^5\le nm^2\le 2^{42}t^5$. Otherwise, for an integer $L\ge1$ with $m^7 2^{L-1}\le n^4<m^7 2^L$, the proof gives
\[
 t^4\le m^3\min(m,L)\le18\cdot128^3 t^4.
\]
Taking logarithms and roots gives \eqref{eq:binary} with $C=\ceil{1/\eta}$. The formalization also proves \eqref{eq:max}, the threshold equivalence with \eqref{eq:median}, and the examples $N_8$ and $N_9$. It checks the table definition against actual lists of matching starts and $F_m$ against avoidance of an all-zero factor. The general alphabet and quota arguments, the real-variable estimates and the asymptotic expansion are proved on paper.

\paragraph{Research process.}
OpenAI Codex assisted with the literature search, mathematical arguments, Lean formalization, checks and writing. Python was used for finite tests and integer computations.

\medskip
\noindent{\footnotesize
\textsc{Xiaobing Ma}\enspace\href{https://orcid.org/0009-0009-4551-1916}{ORCID 0009-0009-4551-1916}\par
\noindent\textsc{Kezhuo Yang}\enspace\href{https://orcid.org/0009-0008-8261-0596}{ORCID 0009-0008-8261-0596}\par
\noindent\textsc{Daoyan Chen}\enspace\href{mailto:2024312149@stu.hit.edu.cn}{\texttt{2024312149@stu.hit.edu.cn}}\par}
\end{document}